%% file: fk-four-arm.tex
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,hmargin=1.05in,vmargin=0.92in]{geometry}
\usepackage[unicode,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\hypersetup{pdftitle={The bulk alternating four-arm exponent of critical FK-Ising},pdfauthor={Yan Ru Pei},pdfkeywords={FK-Ising, random-cluster model, alternating arm exponents, multiple SLE, Green's function}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\D}{\mathbb D}
\newcommand{\Z}{\mathbb Z}

\newcommand{\SLE}{\mathrm{SLE}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\,#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{The bulk alternating four-arm exponent\\of critical FK-Ising}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{November 18, 2026}
\begin{document}
\maketitle
\begin{abstract}
We give a two-interface proof that the bulk alternating four-arm exponent of critical FK-Ising on the square lattice is \(35/24\). The four arms are two primal-open paths and two dual-open paths in alternating order. By joining separated arms to four alternating wired and free boundary arcs, we force both FK exploration interfaces to approach the center. Convergence to global two-curve Schramm--Loewner evolution given the pairing of the four boundary marks and Zhan's Green function bound give the upper estimate, which matches the previously established lower estimate. For other cluster weights \(1<q<4\), the same argument yields the upper estimate conditional on the two-interface convergence and the exact exponent if chordal convergence also holds.
\end{abstract}
\input{sec1-introduction}
\input{sec2-two-curve}
\input{sec3-attachment}
\clearpage

\input{references}
\end{document}

%% file: sec1-introduction.tex
\section{Introduction}

An alternating four-arm event is the existence of two primal-open and two dual-open paths across an annulus, in alternating order. We give a proof of its bulk exponent for critical FK-Ising using a domain with two exploration interfaces.

Let \(\Lambda_r=[-r,r]^2\cap\Z^2\), and let \(\varphi_q\) be the critical infinite-volume random-cluster measure on \(\Z^2\), with edge parameter \(p_c(q)=\sqrt q/(1+\sqrt q)\). An open dual edge is the dual of a closed primal edge. For positive integers \(r<R\), let \(A_4(r,R)\) be the event that four disjoint paths cross the square annulus from its inner to its outer boundary, alternating between primal-open and dual-open in cyclic order. Dual paths use the corresponding dual boundaries, a bounded lattice distance from the primal boundaries. Set \(\pi_4(r,R)=\varphi_q[A_4(r,R)]\). Throughout, the cluster weight \(q\) is fixed.

\begin{theorem}[Critical FK-Ising]\label{thm:ising}
For \(q=2\), let \(r_4\) be a fixed microscopic threshold for four arms, as in \cite[Section~6]{dmt}. For every \(u>0\) there is a finite \(T_u\) such that for all integers \(R>r\ge r_4\) with \(R/r\ge T_u\),
\[
 (r/R)^{35/24+u}\le \pi_4(r,R)\le (r/R)^{35/24-u}.
\]
In particular, \(\log\pi_4(r,R)/\log(r/R)\) converges to \(35/24\) as \(R/r\to\infty\), uniformly over these inner radii.
\end{theorem}

Duminil-Copin, Garban and Pete attribute the value \(35/24\) to work of Duminil-Copin and Garban \cite[Section~1.2, before (1.3)]{dgp}. Wu's published theorem states the same value \cite[Theorems~3--4, equation~(8)]{wu}. Its proof uses a chordal \(\SLE\) estimate on repeated returns of a single curve. Gao, Nolin and Qian identified a gap in the argument for the interior upper estimates used there \cite[Section~1.1 and Remark~6.3]{gnq}. Their four-arm bound treats \(8/3<\kappa\le 4\), whereas FK-Ising has \(\kappa=16/3\).

The exponents of K\"ohler-Schindler and Lehmkuehler \cite[Theorems~1.1--1.3]{ksl} concern paths in the site coloring obtained by independently coloring FK clusters. Their separate FK estimates \cite[Definition~2.4 and Corollary~2.5]{ksl} use universal arm bounds.

The upper bound below uses an attachment of the four lattice arms to four alternating boundary arcs. The resulting configurations must have two exploration interfaces approaching the inner box. Indeed, each interface joins adjacent boundary marks and separates the boundary arc between those marks from the other three arcs. The attached arm on each side reaches the inner box, so the separation has to persist to that box. The probability of a simultaneous visit can then be bounded at a fixed annulus ratio using convergence to global \(2\)-\(\SLE\) and Zhan's two-curve estimate \cite[Theorem~1.1, equation~(1.3)]{zhan}. Quasi-multiplicativity converts fixed-ratio bounds to the uniform exponent. For \(1<q<4\), this yields a conditional upper bound with exponent \((12-\kappa)(\kappa+4)/(8\kappa)\), where \(\kappa=4\pi/\arccos(-\sqrt q/2)\). The upper bound requires convergence given the pairing of the boundary marks. The matching lower estimate requires chordal convergence and comes from \cite[Theorem~1.4 and Section~6]{thermal}.

%% file: sec2-two-curve.tex
\section{From two interfaces to the arm exponent}\label{sec:two-curve}

Fix \(1<q<4\). Write
\[
 \kappa=\frac{4\pi}{\arccos(-\sqrt q/2)}\in(4,6),
 \qquad \alpha_4(q)=\frac{(12-\kappa)(\kappa+4)}{8\kappa}.
\]
Use square-lattice approximations \(D_N\) to \(N\D\), with four marked medial boundary points in clockwise order. After division by \(N\), the mark \(m_{i,N}\) converges to \(m_i\), and the four limiting marks are distinct. Use interior approximations with simply connected boundaries and mark convergence in the marked Carath\'eodory sense, for instance the component of the union of lattice faces in \(N\D\) containing the origin. Write \(A_i\) for the arc just before \(m_i\) in clockwise order, with the corresponding discrete arcs denoted \(A_{i,N}\). The arcs \(A_{1,N},A_{3,N}\) are wired and \(A_{2,N},A_{4,N}\) are free, with the alternating convention of \cite[equation~(1.2)]{bpw}. The law on \(D_N\) is \(\varphi_{q,N}\). Label the two exploration interfaces by the marks \(m_{1,N}\) and \(m_{3,N}\) at which they start, and write \(\vartheta_N\) for their link pattern.

The conditional statements below use two specific convergence hypotheses.
\begin{description}
\item[\((\mathrm H)\)] In disk approximations with opposite Dobrushin marks \(-1,1\), the rescaled chordal FK interface converges in law to chordal \(\SLE_\kappa\), in the uniform metric modulo reparametrization. This is the chordal input to the lower estimate in \cite[Section~6]{thermal}.
\item[\((\mathrm H_2')\)] Given each link pattern \(\alpha\), the rescaled interface pair in \(D_N\) converges in law to global \(2\)-\(\SLE_\kappa\) with pattern \(\alpha\). Convergence is for the maximum of the two uniform distances modulo reparametrization and along all mesh sequences for which the conditioning event has positive probability.
\end{description}

\begin{theorem}\label{thm:general}
Assume \((\mathrm H_2')\). For every \(u>0\) there exists \(T_u<\infty\) such that
\[
 \pi_4(r,R)\le (r/R)^{\alpha_4(q)-u}
 \qquad\text{if } R>r\ge r_4,\quad R/r\ge T_u.
\]
If \((\mathrm H)\) also holds, the same quantifiers give the lower bound \(\pi_4(r,R)\ge(r/R)^{\alpha_4(q)+u}\), after enlarging \(T_u\).
\end{theorem}

\begin{samepage}
The input from the lattice is a comparison of probabilities at each fixed annulus ratio. We prove it in Section~\ref{sec:attachment}. In the statement, \(\Lambda_{2r}\) denotes the geometric square when tested against the interface traces.

\begin{lemma}[Attachment to four arcs]\label{lem:attachment}
Fix \(L\in(0,1/32)\). There are \(c>0\), \(M\ge32\), and finite thresholds \(r_0,N_0\) such that whenever \(N\ge N_0\), \(R=\lfloor LN\rfloor\), and \(r_0\le r\le R/M\),
\[
 \varphi_{q,N}[\text{both interfaces meet }\Lambda_{2r}]
 \ge c\,\pi_4(r,R).
\]
\end{lemma}
\end{samepage}

\begin{proof}[Proof of Theorem~\ref{thm:general}]
Fix \(0<\epsilon<1/(2M)\), and set \(R=\lfloor LN\rfloor\), \(r=\lceil\epsilon R\rceil\). These radii satisfy the attachment lemma for sufficiently large \(N\). After division by \(N\), the square \(\Lambda_{2r}\) is contained in the closed disk \(\overline B(0,3\epsilon L)\) for all sufficiently large \(N\), since \(2\sqrt2<3\). Write \(E_N\) for both rescaled interfaces meeting this disk.

There are two noncrossing patterns, \(\{(m_1,m_2),(m_3,m_4)\}\) and \(\{(m_1,m_4),(m_3,m_2)\}\). In both patterns \(m_1,m_3\) separate \(m_2,m_4\) along the boundary. Thus the endpoints satisfy the hypotheses of Zhan's two-curve estimate \cite[Theorem~1.1, equation~(1.3)]{zhan} for each pattern. The global \(2\)-\(\SLE_\kappa\) law has the conditional-resampling description of \cite[Section~2.1]{zhan}.

The two-curve event of meeting a fixed closed disk is closed because the distance of each trace from the origin is continuous in the uniform metric modulo reparametrization. For each \(N\), bound \(\varphi_{q,N}(E_N)\) above by the sum of its conditional probabilities over the patterns with positive probability. Portmanteau and \((\mathrm H_2')\) bound the limit superior of each summand by the corresponding continuum probability. Zhan's bound then gives
\[
 \limsup_{N\to\infty}\varphi_{q,N}(E_N)
 \le 2C_{\kappa}(3\epsilon L)^{\alpha_4(q)}.
\]
Here the distance from the origin to \(\partial\D\) is one. For the closed disk, apply (1.3) with a slightly larger radius and decrease it to \(3\epsilon L\). Since \(0<L<1\), the sequence \(\lfloor LN\rfloor\) takes every sufficiently large integer value. The attachment inequality therefore gives a constant \(C_*\) independent of \(\epsilon\) such that
\begin{equation}\label{eq:ratio}
 \limsup_{R\to\infty}\pi_4(\lceil\epsilon R\rceil,R)
 \le C_*\epsilon^{\alpha_4(q)} .
\end{equation}

To iterate, write \(a=\alpha_4(q)\) and take \(c_{\rm qm}\in(0,1]\) from \cite[Proposition~6.3, inequality~(6.4)]{dmt}, so that
\[
 c_{\rm qm}\,\pi_4(r,R)\le\pi_4(r,s)\pi_4(s,R)
 \quad\text{for }r_4\le r<s<R.
\]
For fixed \(\epsilon\), choose an integer \(R_0(\epsilon)\) large enough that \eqref{eq:ratio} gives \(\pi_4(\lceil\epsilon s\rceil,s)\le 2C_*\epsilon^a\) for all \(s\ge R_0(\epsilon)\). Increase \(R_0(\epsilon)\) if necessary so \(\lfloor\epsilon s\rfloor\ge r_4\) for this range. The same probability bound holds with \(\lfloor\epsilon s\rfloor\) as the inner radius by monotonicity in that radius.

For arbitrary \(R>r\ge r_4\), let \(t=\max\{r,R_0(\epsilon)\}\). When \(R\ge t\), start at \(s_0=R\) and put \(s_{i+1}=\lfloor\epsilon s_i\rfloor\) up to the first term below \(t\), say \(s_{m+1}<t\). Then \(s_m\ge r\), so \(\pi_4(r,R)\le\pi_4(s_m,R)\) if \(m\ge1\). Repeated quasi-multiplicativity bounds the last probability by
\[
 \bigl(K\epsilon^a\bigr)^m,\qquad
 K=\max\{1,2C_*/c_{\rm qm}\}.
\]
The same upper bound for \(\pi_4(r,R)\) holds trivially if \(m=0\). Floors cost at most \((1-\epsilon)^{-1}\) in the iterates, so \(\epsilon^{m+1}R<t+(1-\epsilon)^{-1}\). Choose \(\epsilon\) so small that \(\beta=a-\log K/\log(1/\epsilon)>0\). It follows that
\[
 (K\epsilon^a)^m=(\epsilon^m)^\beta
 \le
 \left(\frac{t+(1-\epsilon)^{-1}}{\epsilon R}\right)^\beta
 \le C_{\epsilon}(r/R)^\beta,
\]
uniformly in \(r\ge r_4\). In the last inequality use \(t\le (1+R_0(\epsilon)/r_4)r\). This estimate with an enlarged constant also covers \(R<t\), when \(R/r\) is bounded in terms of \(\epsilon\). For the prescribed \(u>0\), take \(\epsilon\) small enough for \(\beta>a-u/2\), then raise \(T_u\) to absorb \(C_\epsilon\). This proves the upper bound with no exchange between the fixed-ratio scaling limit and the limit of large annulus ratios.

For the lower bound, apply \cite[Theorem~1.4]{thermal} at \(j=2\) under its chordal input \((\mathrm H)\). Its exponent \((64-(\kappa-4)^2)/(8\kappa)\) equals \(a\). This application uses the chordal convergence and the lower half of Wu's interior estimate \cite[Proposition~3, equation~(20)]{wu}, as specified in \cite[Section~6]{thermal}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ising}]
Chelkak, Duminil-Copin, Hongler, Kemppainen and Smirnov \cite[Theorem~2]{cdhks} supply \((\mathrm H)\) at \(q=2\). Beffara, Peltola and Wu \cite[Sections~1.2--1.3 and Proposition~1.4 with \(N=2\)]{bpw} supply \((\mathrm H_2')\) for the alternating boundary convention used here. Their global two-curve law agrees with Zhan's by the resampling characterization and uniqueness \cite[Proposition~4.9]{bpw}. Substituting \(\kappa=16/3\) in \(\alpha_4(q)\) gives \(35/24\).
\end{proof}

%% file: sec3-attachment.tex
\section{Attaching alternating arms to four arcs}\label{sec:attachment}

We use a local comparison from \cite[equation~(2.4)]{dmt} and the uniform estimates for crossings of discrete quadrilaterals in \cite[Theorem~1.2]{dmt}. The first applies to any event determined by edges well inside the domain, regardless of monotonicity. The second bounds a primal or dual crossing probability below uniformly over boundary conditions whenever the corresponding extremal length is bounded. The dual bound follows by switching the crossing direction and using planar duality.

\paragraph{The separation input.}
We use the following part of Li's fenced arm-separation lemma \cite[Appendix~D, Lemma~D.1, pp.~165--166]{li}. Fix sufficiently small \(\eta>0\). For all sufficiently large \(r\), and for \(R/r\) greater than a fixed constant, the following event has probability at least a constant times \(\pi_4(r,R)\). The four alternating arms have outer endpoints \((x_i,R)\) in four ordered slots on the top edge, of widths \(2\eta R\) and mutual gaps at least \((1-8\eta)R/5\). For each \(i\), the arm is joined within the square \(Q_i=(x_i,R)+[-\sqrt\eta R,\sqrt\eta R]^2\) to a horizontal crossing of its own type in
\begin{equation}\label{eq:fence}
 [x_i-\eta R,x_i+\eta R]\times[(1+\eta^{3/4})R,(1+\sqrt\eta)R].
\end{equation}
We have dropped the analogous requirements on the inner endpoints.

In Li's annular definition (p.~45) the arms are indexed counterclockwise, whereas the slots in Appendix~D are listed from left to right along the top edge, hence clockwise. We match the cyclic orders by reading the slots in reverse for the counterclockwise labels and then write the attached arms in left-to-right order. This relabeling preserves the geometric witnesses and alternation, with a possible change of starting type. The printed slot and gap lengths partition a segment of length \(R\). They may be read on such a segment of the top side of the square of radius \(R\), which has length \(2R\). The separation argument places the endpoints in the prescribed intervals by bounded-modulus extensions \cite[proof of Lemma~D.4, p.~169]{li}. We use only the lower bound on the gaps and the outer fence description \eqref{eq:fence}.

In the proof of Li's Lemma~D.4, the uniform bound of Lemma~D.3 applies after conditioning on the arms to the preceding dyadic radius, as in the first inequality of Lemma~D.4. Indeed, the full arm event implies the shorter event, which is measurable outside each doubled rectangle in Figure~D.3. The domain Markov property gives the requisite uniform conditional bound on failure of separability there. Li's subsequent extension from separated endpoints to prescribed slots is the RSW step described on p.~169 with references to Manolescu's Lemmas~2.3.6--2.3.8.

\begin{proof}[Proof of Lemma~\ref{lem:attachment}]
Choose \(\eta<10^{-4}\) so that the gaps exceed \(10\sqrt\eta R\). Fix \(L<1/32\) and take \(M\ge32\) to accommodate the range of the separation input. All geometry below is in lattice units. We allow changes of a bounded number of lattice spacings in rectangle sides and in the precise convention for primal and dual endpoints. The strict overlaps and separations in the construction are of order \(R\) with positive constants once \(\eta,L\) are fixed. They therefore persist for large \(R\).

\paragraph{Fix the locations and types.}
Partition each endpoint slot into at most 17 bins of width at most \(\eta R/8\). There is a bin tuple and a choice of the type sequence \((\sigma_1,\ldots,\sigma_4)\) such that the event \(F\) of the fenced arms with these bin and type restrictions satisfies
\[
 \varphi_q(F)\ge c_1\,\pi_4(r,R).
\]
In fact, the union over at most \(2\cdot17^4\) choices contains the separation event. For the chosen tuple let \(\widehat x_i\) be the center of bin \(i\). Then \(|x_i-\widehat x_i|\le\eta R/16\) for every possible endpoint in the bin. Each witness of type \(\sigma_i\) lies in the annulus or its own square \(Q_i\). Thus \(F\) depends only on edges in \(\Lambda_{2R}\), while \(\Lambda_{4R}\subset D_N\) for all large \(N\). Conditionally on the exterior of \(\Lambda_{4R}\), both \(\varphi_q\) and \(\varphi_{q,N}\) restrict to FK laws with induced boundary conditions. Comparing each to the free law on \(\Lambda_{4R}\) using \cite[equation~(2.4)]{dmt} gives
\begin{equation}\label{eq:comparison}
 \varphi_{q,N}(F)\ge c_{\rm mix}^2\varphi_q(F).
\end{equation}

\paragraph{Meet each fence in a fixed rectangle.}
For each \(i\) use the vertical crossing rectangle
\[
 V_i=[\widehat x_i-\eta R/4,\widehat x_i+\eta R/4]
       \times[(1+\eta^{3/4}/2)R,(1+2\sqrt\eta)R].
\]
Its horizontal span lies strictly inside the span of every fence for its bin, and its vertical span strictly contains the vertical span in \eqref{eq:fence}. A vertical \(\sigma_i\)-crossing of \(V_i\) intersects the horizontal \(\sigma_i\)-crossing in \eqref{eq:fence} by planar crossing in the rectangle given by their overlapping spans. Hence the vertical crossing joins the arm to the upper part of \(V_i\). Each \(V_i\) avoids \(\Lambda_R\) and all \(Q_j\) for \(j\ne i\), for every choice of endpoints in the selected bins.

\paragraph{Continue to the corresponding boundary arc.}
Assign arm \(i\) to \(A_{i,N}\) if \(\sigma_1\) is primal and to \(A_{i+1,N}\) if \(\sigma_1\) is dual, using indices modulo four. The primal arms go to wired arcs and the dual arms to free arcs. The assignment preserves the cyclic order. We next arrange disjoint chains of crossing domains from the upper parts of the \(V_i\) to compact subarcs of their assigned boundary arcs, all outside \(\Lambda_{(1+\sqrt\eta)R}\).

The first member of chain \(i\) is a horizontal crossing rectangle
\[
 [\widehat x_i-\eta R,\widehat x_i+\eta R]
 \times[(1+3\sqrt\eta/2)R,(1+3\sqrt\eta/2+\eta/2)R].
\]
Its crossing meets the vertical crossing of \(V_i\). To construct the remainder, in the annulus between the square of radius \((1+2\sqrt\eta)R\) and the disk boundary, choose disjoint simple arcs from the tops of the \(V_i\) to the assigned compact subarcs. Such arcs exist because both sets of contacts have the same cyclic order. One can cut the annulus along the first simple arc and draw the remaining three in the resulting topological rectangle in their linear order. Choose the arcs polygonal in the interior and meeting the smooth outer boundary transversely. Thicken each by a positive width, keeping the resulting corridors disjoint, and continue each through the upper portion of its own \(V_i\) to the first rectangle. Compactness of the paths away from their contacts and positive separation between the normalized bins give room for this thickening. There are finitely many normalized bin tuples, and \(R/N\to L\), so a uniform lower bound on the corridor widths relative to \(R\) can be used for large \(N\).

In each corridor take a finite chain of rectangles in the interior with transverse overlaps, ending in a discrete quadrilateral with a side on the assigned boundary arc. The crossing of each chain member must intersect the next one. Such chains can be made along an axis-parallel polygonal route by using transverse rectangles at turns and at joins between parallel segments, with positive overlap on both sides. At the outer boundary, the terminal quadrilateral is the lattice approximation of a small collar of the indicated subarc and overlaps the preceding rectangle transversely. The width and size of all crossings and the transverse-overlap margins are fixed in units of \(R\). Each chain together with its \(V_i\) is disjoint from the other chains and their \(V_j\), and every chain member avoids \(\Lambda_{(1+\sqrt\eta)R}\). Thus the chain members other than \(V_i\) avoid even the possible \(Q_i\). The number and extremal lengths of all quadrilaterals are bounded uniformly in \(N,r\) and in the bin choice. The same chains are used for primal and dual crossings, with the latter carried by dual edges.

\paragraph{Glue under exterior conditioning.}
Let \(B_P\) and \(B_D\) be the disjoint sets of primal edge variables that determine the crossings in the primal and dual corridors, respectively, including their \(V_i\). Let \(C_P\) be the event of all required primal crossings and \(C_D\) the event of all required dual crossings. With the exterior of \(B_P\) fixed, \(F\) is increasing in its edge variables. In fact the dual arms avoid \(B_P\) inside \(\Lambda_R\), and their outer witnesses lie only in their own squares \(Q_j\), disjoint from \(B_P\). Edges added in \(B_P\) can only help the primal witnesses and preserve the dual ones. The analogous argument shows that \(F\) is decreasing on \(B_D\) for fixed exterior.

Given the respective exterior, the probability of \(C_P\) is bounded below by a constant \(c_P>0\), and that of \(C_D\) by a constant \(c_D>0\). Each individual bound follows from the domain Markov property and \cite[Theorem~1.2]{dmt}, including for the terminal quadrilaterals. Apply FKG to the increasing primal events to bound their intersection, and to the decreasing dual events for the dual intersection. The aspect ratio of \(V_i\) is of order \(\eta^{-1/2}\), which is fixed. Use conditional FKG on \(B_P\) for \(F\) and \(C_P\). Next use conditional FKG on \(B_D\) for \(F\cap C_P\) and \(C_D\), since \(C_P\) is exterior to \(B_D\). Together with \eqref{eq:comparison}, these two applications give
\begin{equation}\label{eq:all}
 \varphi_{q,N}(F\cap C_P\cap C_D)
 \ge c_Dc_P\varphi_{q,N}(F)
 \ge c_Dc_Pc_{\rm mix}^2 c_1\,\pi_4(r,R).
\end{equation}

\paragraph{Both interfaces approach the inner square.}
On the event in \eqref{eq:all}, each boundary arc is joined to the inner square by a path of its type. The primal path meets the corresponding wired arc and the dual path meets the dual wired boundary segment along the corresponding free arc. These are actual open connections from the annulus to the designated arcs. Only the continuation to the boundary itself uses the boundary convention.

Use the planar medial embedding with local resolutions at touching vertices. The exploration paths can be made disjoint simple paths by displacements of a bounded number of lattice spacings within the medial embedding. This is the pairing of medial half-edges separating primal-open from dual-open edges. It also keeps the paths disjoint from the interiors of the open paths of both types. Boundary contacts can be displaced slightly into a boundary collar preserving the same separation, keeping the boundary attachment points on their open arcs. Each interface joins adjacent marks since the two interfaces do not cross. An interface between adjacent marks separates the open boundary arc between them from the complementary open boundary arc, by the crosscut separation property. This applies to the resolved traces even if the original medial interface touches the boundary elsewhere.

For a given interface, follow the attached arm from its intervening boundary arc to the inner square. Join its inner endpoint to that of an arm from another arc by a path along the inner square boundary, with a bounded local displacement for dual endpoints. Follow the second arm back to its assigned arc. The resulting path must intersect the interface, and the two attached arms lie off the resolved interface. Thus an intersection occurs on the joining segment, within a bounded lattice distance of \(\Lambda_r\). Apply the same argument to the other interface. Increasing \(r_0\) ensures that both original traces then meet \(\Lambda_{2r}\). Now \eqref{eq:all} gives the attachment inequality.
\end{proof}

%% file: fk-four-arm.bbl
\begin{thebibliography}{10}

\bibitem{bpw}
Vincent Beffara, Eveliina Peltola, and Hao Wu.
\newblock On the uniqueness of global multiple SLEs.
\newblock \emph{Annals of Probability}, 49(1):400--434, 2021.
\newblock \doi{10.1214/20-AOP1477}. \arxiv{1801.07699v2}.

\bibitem{cdhks}
Dmitry Chelkak, Hugo Duminil-Copin, Cl\'ement Hongler, Antti Kemppainen, and Stanislav Smirnov.
\newblock Convergence of Ising interfaces to Schramm's SLE curves.
\newblock \emph{Comptes Rendus Math\'ematique}, 352(2):157--161, 2014.
\newblock \doi{10.1016/j.crma.2013.12.002}.

\bibitem{dgp}
Hugo Duminil-Copin, Christophe Garban, and G\'abor Pete.
\newblock The near-critical planar FK-Ising model.
\newblock \emph{Communications in Mathematical Physics}, 326(1):1--35, 2014.
\newblock \doi{10.1007/s00220-013-1857-0}. \arxiv{1111.0144v4}.

\bibitem{dmt}
Hugo Duminil-Copin, Ioan Manolescu, and Vincent Tassion.
\newblock Planar random-cluster model: fractal properties of the critical phase.
\newblock \emph{Probability Theory and Related Fields}, 181:401--449, 2021.
\newblock \doi{10.1007/s00440-021-01060-6}. \arxiv{2007.14707v2}.

\bibitem{gnq}
Yifan Gao, Pierre Nolin, and Wei Qian.
\newblock Up-to-constants estimates on four-arm events for simple conformal loop ensemble.
\newblock \arxiv{2504.06202v1}, 2025.

\bibitem{ksl}
Laurin K\"ohler-Schindler and Matthis Lehmkuehler.
\newblock The fuzzy Potts model in the plane: scaling limits and arm exponents.
\newblock \emph{Probability Theory and Related Fields}, 191:287--359, 2025.
\newblock \doi{10.1007/s00440-024-01319-8}. \arxiv{2209.12529v2}.

\bibitem{li}
Jhih-Huang Li.
\newblock \emph{Universality of the Random-Cluster Model and Applications to Quantum Systems}.
\newblock Doctoral thesis no.~5155, University of Geneva, 2017.
\newblock \href{https://www.unige.ch/~lijh/research/personal/thesis.pdf\#page=193}{Appendix~D}.

\bibitem{thermal}
Yan Ru Pei.
\newblock Mixing-rate and thermal exponents for planar random-cluster models.
\newblock Zenodo, 2026. \doi{10.5281/zenodo.24293388}.

\bibitem{wu}
Hao Wu.
\newblock Polychromatic arm exponents for the critical planar FK-Ising model.
\newblock \emph{Journal of Statistical Physics}, 170(6):1177--1196, 2018.
\newblock \doi{10.1007/s10955-018-1983-3}. \arxiv{1604.06639v4}.

\bibitem{zhan}
Dapeng Zhan.
\newblock Two-curve Green's function for \(2\)-SLE: the interior case.
\newblock \emph{Communications in Mathematical Physics}, 375:1--40, 2020.
\newblock \doi{10.1007/s00220-020-03725-0}. \arxiv{1806.09663v2}.

\end{thebibliography}
